\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,left=29mm,right=29mm,top=27mm,bottom=27mm,
  headheight=15pt,headsep=11pt,footskip=27pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{link}{RGB}{12,61,105}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={A sign sequence of length 451,007 and discrepancy three},
  pdfauthor={Junwei Gan},
  pdfsubject={Finite Erdos discrepancy and completion counts},
  pdfkeywords={Erdos discrepancy, sign sequences, computer-assisted proof}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathop{\rm D}\nolimits}
\newcommand{\NN}{451{,}007}
\newcommand{\MM}{451{,}008}
\newcommand{\F}{\mathcal{F}}
\newcommand{\issue}[2]{\href{https://github.com/google-deepmind/alphaevolve_repository_of_problems/issues/23\#issuecomment-#1}{#2}}
\newcommand{\sha}[1]{\par\smallskip\noindent\makebox[\linewidth][c]{\small\ttfamily #1}\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries A sign sequence of length 451,007\\[3pt]and discrepancy three\par}
  \vspace{10pt}
  {\large Junwei Gan\par}
  \vspace{3pt}
  27 December 2026
\end{center}
\begin{abstract}
We construct a sequence of $\NN$ signs of Erd\H{o}s discrepancy three,
improving on a public witness by $992$ terms. Changing signs only at
primes greater than $\NN/4$ gives more than $2^{7751}$ solutions. We
compute the exact count and show that this family has Hamming diameter
$10{,}872$, although every component under single sign changes has just
three members. Any solution one term longer must differ from each member
in at least five old positions if the last sign is positive and at least
three if it is negative. In either case an edit is required among the
first $443{,}351$ positions. The source includes the signs and the data
for replaying the construction.
\end{abstract}

\section{The finite discrepancy problem}
For $x=(x_1,\ldots,x_n)\in\{-1,1\}^n$, write
\[
 H_x(d,k)=\sum_{j=1}^k x_{jd},\qquad
 \D(x)=\max_{\substack{d,k\ge 1\\dk\le n}}|H_x(d,k)|.
\]
Let $C(3)$ be the largest $n$ for which some $x$ has $\D(x)\le 3$.
No multiplicativity is imposed. This maximum is finite by Tao's theorem
\cite{tao}. Indeed, if arbitrarily long such sequences existed, their
prefixes would form an infinite finitely branching tree. An infinite path
would contradict that theorem.

Konev and Lisitsa \cite{konev} obtained $130{,}000$ terms. In the
AlphaEvolve Problem~40 discussion, \texttt{jblack874} used incremental
SAT repair \cite{black}, \texttt{pgprendergast} reached $447{,}523$
\cite{prendergast}, and \texttt{danielkim-research} reached $450{,}015$
\cite{kim}. Starting from the last witness, we change $17{,}840$ signs
in the overlap and add $992$ terms. Write $a$ for the resulting sequence
\cite{gan} and $N=\NN$.

\begin{theorem}\label{thm:witness}
The sequence $a$ has $\D(a)=3$. In particular, $C(3)\ge \NN$.
\end{theorem}

\begin{proof}
Read the signs as specified in Section~\ref{sec:data}. For each $d$ from
$1$ to $N$, start a sum at zero. Visit $d,2d,\ldots,\lfloor N/d\rfloor d$
in order, adding the sign at each position and recording the new sum.
After $k$ additions the sum is $H_a(d,k)$. The complete tally is
\begin{center}
\small
\setlength{\tabcolsep}{5.2pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Sum & $-3$ & $-2$ & $-1$ & $0$ & $1$ & $2$ & $3$\\
\midrule
Count & 83,937 & 470,590 & 1,478,973 & 1,872,805 & 1,480,282 & 470,999 & 83,819\\
\bottomrule
\end{tabular}
\end{center}
\noindent
These counts sum to $\sum_{d=1}^N\lfloor N/d\rfloor=5{,}941{,}405$,
so they account for every admissible pair. Already $H_a(1,91)=3$.
\end{proof}

A second computation visits endpoints $i$ in increasing order. At endpoint
$i$, add $a_i$ to a separate counter for every divisor $d$ of $i$.
The updated value is $H_a(d,i/d)$. This order gives the same histogram.

Sections~2--4 describe the search. Sections~5--7 count and compare
solutions near $a$. Sections~8--9 bound the changes needed for extension.
The certificate in Section~\ref{sec:data} suffices to check the lower bound.\newpage

\section{Repairing a partial sequence}\label{sec:search}
The starting vector of length $450{,}015$ has total sum $3$ and its
step-$41$ progression ends at $-3$. Since $41$ divides $450{,}016$,
neither next sign works. A search which keeps every previous entry
must stop here. We instead keep an initial segment of length $K$, choose
a target length $L$, and free the remaining positions. Some trials fix
an additional interval inside the free region.

\subsection*{Pruning one progression}
Call the positions $d,2d,\ldots,\lfloor L/d\rfloor d$ a row. Its $j$th sum
has parity $j$. An even sum must lie in $\{-2,0,2\}$, and adding either
sign then keeps the next sum within the bound. Thus the last term of
an odd-length row imposes no new restriction on that row. Rows shorter
than four can be omitted altogether.

For a given row put $r=\lfloor K/d\rfloor$ and let $u$ be the last even
index in the row. Skip it if $r\ge u$. For $r<j\le u$, let $A_j$ be the set
of signs currently available at $jd$. Starting at the known sum
$R_r=\{H_x(d,r)\}$, with $H_x(d,0)=0$, use the forward and reverse recurrences
\[
 R_j=(R_{j-1}+A_j)\cap[-3,3],\qquad
 B_u=R_u,\qquad B_{j-1}=R_{j-1}\cap(B_j-A_j).
\]
The operations on sets are elementwise sums and differences. The forward
sets are intervals on a parity grid with spacing two. A fixed sign shifts
an interval, and the two shifts of an interval by free signs are adjacent
or overlapping on the new grid. Clipping and the reverse intersections
preserve this form.

A sign $v\in A_j$ is supported exactly when
$(R_{j-1}+v)\cap B_j\ne\varnothing$. Indeed, a state in the intersection
joins a reachable prefix to a feasible suffix of this row. If only one
sign is supported, set the shared position $jd$ to that sign in every
row. Repeat until a row is impossible or no new sign is fixed. A nonempty
set in each row alone need not give a simultaneous solution.

\subsection*{Joining rows in a Boolean formula}
Each remaining sign has one Boolean variable shared by its rows. Within
a row write $Q_j(t)$ for the predicate that its $j$th sum is at least $t$.
For $X=[x_{jd}=1]$ the transition is
\[
 Q_j(t)\ \longleftrightarrow\
 (X\land Q_{j-1}(t-1))\lor(\neg X\land Q_{j-1}(t+1)).
\]
Thresholds at or below the permitted minimum are true and those above the
maximum false. Use the transition also at these boundary thresholds to
exclude out-of-range moves. The compiler reuses literals for fixed shifts.
Induction from the fixed starting sum then identifies every threshold
with its intended value.

We used CaDiCaL (1.9.5 and 3.0) through Python-SAT. The parent suggests values
for the free signs. Temporary assumptions can fix some of these values.
A conflict under assumptions permits a new attempt after releasing
nearby positions. Each decoded model is checked on the original rows.

For instance, if a row starts the free region at $+2$, its next free
sign can be either sign. If the following sign is fixed at $+1$, a
first choice of $+1$ would give $+4$ after two steps. The reverse pass
forces $-1$ at the first position, which may itself lie on another row.
\newpage

\section{Search history and computational cost}
The table follows one chain of solutions. An edit changes an old sign
relative to the immediate parent. Blank entries in the $K$ column denote
depth-first extension. At a new index $i$, this extension updates only
the rows whose steps divide $i$, trying the sign opposite to the sum of
their current balances first (positive at a tie).
\begin{center}
\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}rrrrl@{}}
\toprule
Parent & $K$ & Result & Edits & Operation\\
\midrule
450,015 & 442,000 & 450,016 & 1,169 & Tail repair\\
450,016 & 441,850 & 450,151 & 1,550 & Also fix $445{,}000$ through $446{,}000$\\
450,151 & & 450,155 & 0 & Append four signs\\
450,155 & 444,000 & 450,505 & 1,673 & Tail repair\\
450,505 & 444,260 & 450,889 & 1,485 & Tail repair\\
450,889 & & 450,891 & 0 & Append two signs\\
450,891 & 443,000 & 450,901 & 448 & Tail repair\\
450,901 & & 450,903 & 0 & Append two signs\\
450,903 & 439,900 & 451,003 & 1,129 & Relax conflicting assumptions\\
451,003 & 446,900 & 451,007 & 1 & Flip position $451{,}003$ and append four\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The original program checked every accepted vector. The source data in
Section~\ref{sec:data} allow a separate replay of the table without a solver.

\subsection*{Where the search advanced}
The run that reached $450{,}889$ started from the $450{,}505$ parent even
though a $450{,}611$ parent was available. Keeping the first $448{,}028$,
$446{,}825$ or $445{,}662$ signs of the shorter parent led to a conflict on
step $5{,}122$ during propagation. At $K=444{,}260$ propagation forced
$933$ signs and left $5{,}696$ free. This attempt succeeded. The choice
of a shorter parent gave a useful branch, although this observation
does not isolate the effect of parent length.

For the step to $451{,}003$ the solver initially fixed $7{,}865$ additional
signs by assumptions. A conflict identified neighborhoods to release,
leaving $2{,}229$ assumptions. After a conflict budget was reached,
a second release left $1{,}419$ and a model was found.

\subsection*{Selected compiler and solver measurements}
The following counts come from the original logs. Variables include
thresholds. Conflicts are solver events, not violations in the final
sequence. The last two runs share the same parent and produced the same
vector with different cuts and assumption settings.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Target & $K$ & Signs forced & Variables & Clauses & Conflicts\\
\midrule
450,016 & 442,000 & 795 & 128,106 & 546,932 & 2,811\\
450,151 & 441,850 & 993 & 98,008 & 413,536 & 2,880\\
450,889 & 444,260 & 933 & 87,641 & 369,765 & 5,903\\
451,003 & 439,900 & 983 & 192,898 & 827,852 & 3,057\\
451,007 & 446,900 & 1,211 & 29,734 & 120,142 & 0\\
451,007 & 444,300 & 925 & 88,447 & 372,957 & 0\\
\bottomrule
\end{tabular}
\end{center}
Both final runs changed just one sign. Even the smaller formula required
$12{,}750$ decisions. A zero conflict count does not mean that
propagation alone determined the solution.
\newpage

\section{Replacing a prefix while preserving the tail}
The preceding search already reached length $N$. We made a separate
change to its first $A=260{,}000$ entries, seeking a distinct prefix
that could be reused with different tails. This step illustrates why
a valid prefix can fail when attached to an individually valid solution.

\begin{lemma}\label{lem:splice}
Let $x,x'$ have length $B$ and discrepancy at most three. Fix $H>B$.
Write $s_d(x)=H_x(d,\lfloor B/d\rfloor)$. Suppose that for each $d\le B$
with $s_d(x')\ne s_d(x)$,
\[
 |s_d(x')|+\lfloor H/d\rfloor-\lfloor B/d\rfloor\le3.
\]
Every continuation of $x$ through length at most $H$ with discrepancy
at most three is then also a valid continuation of $x'$.
\end{lemma}
\begin{proof}
Rows with the same terminal sum have the same future sums under a common
continuation. In any other row each remaining term can add at most one
to the absolute sum. Steps greater than $B$ see only the continuation.
\end{proof}

\subsection*{Choosing positions}
Here $B=420{,}000$ and $H=460{,}000$. The public starting vector and
the solution in Section~3 agree through $B$. We considered changing signs
at $hp\le A$ with $p>A/9$ prime, hence $h\le8$. Each affected step
either divides $h$ or is a multiple of $p$. Two such distinct primes
have product greater than $H$, so the large-step tests separate by prime.

For each affected multiple of $p$, each prefix through $H$ must pass the
following sufficient test. Add the absolute sum of its fixed terms to
the number of undetermined terms, including all terms beyond $B$.
Release another position only if this quantity stays at most three.
For steps $d\le8$, let $F_d$ be the sum of the old signs flipped so far
on row $d$. The new row sum equals its old sum minus $2F_d$. Between
consecutive possible edits, if the old sums range from $l$ to $u$, require
\[
 \left\lceil (u-3)/2\right\rceil\le F_d\le
 \left\lfloor(l+3)/2\right\rfloor .
\]
A dynamic program keeps the greatest Hamming distance from the starting
prefix for each vector $(F_1,\ldots,F_8)$, requiring all offsets to return
to zero. Ten passes with different release orders increased the distance
from $10{,}246$ after the first pass to $15{,}276$ after the last.
The replacement affected $16{,}091$ rows. The $12{,}840$ changed terminal
sums all passed Lemma~\ref{lem:splice}.

\subsection*{A fixed-tail comparison}
Attach each of three valid prefixes to the same tail from Section~3.
The first two optimize only to $A$, using $p>A/9$ and $p>A/17$,
respectively. The second keeps the best $128$ states plus a fallback.
All violations below occur after the join.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Prefix & Edits & Bad rows & Bad pairs & Discrepancy\\
\midrule
$h\le8$, prefix only & 18,609 & 448 & 53,553 & 7\\
$h\le16$, bounded search & 21,832 & 1,053 & 35,538 & 7\\
$h\le8$, common continuation & 15,276 & 0 & 0 & 3\\
\bottomrule
\end{tabular}
\end{center}
\newpage

\section{Counting completions at large primes}\label{sec:count}
Put $P=\{p\le N:p\text{ is prime and }4p>N\}$. Let $\F$ consist of the
sequences $y$ of length $N$ with $\D(y)\le3$ that agree with $a$ outside $P$.
There are $27{,}118$ positions in $P$. Only the ordinary partial sums
couple their signs.

\begin{lemma}\label{lem:large}
Suppose $\D(x)\le b$ for a sign sequence of length $n$ and an integer
$b\ge1$. Change signs only at primes $p$ with $(b+1)p>n$. The result
has discrepancy at most $b$ if and only if its ordinary partial sums
lie in $[-b,b]$.
\end{lemma}
\begin{proof}
Necessity follows by taking $d=1$. A progression with step $d>1$ that
meets a changed prime $p$ has $d\mid p$, hence $d=p$. Even the entire
progression has at most $\lfloor n/p\rfloor\le b$ terms. All other
progressions with $d>1$ are unchanged.
\end{proof}

\begin{proposition}\label{prop:count}
Every member of $\F$ has discrepancy exactly three, and
$2^{7751}<T<2^{7752}$, where $T=|\F|$.
\end{proposition}
\begin{proof}
The first 91 signs are fixed. To count the choices, take $B_i=\{-1,1\}$
at positions in $P$ and $B_i=\{a_i\}$ elsewhere. For $-3\le r\le3$ set
\[
 F_0(r)=\mathbf{1}_{r=0},\qquad F_i(r)=\sum_{s\in B_i} F_{i-1}(r-s),
 \qquad T=\sum_{r=-3}^3 F_N(r), \tag{1}
\]
where values outside the seven states are zero. Partitioning prefixes
by the last sign proves the recurrence, and Lemma~\ref{lem:large} makes the
test sufficient. Integer evaluation gives $2{,}334$ decimal digits.
The exact value is given below as prime powers, from which both strict
inequalities follow by integer comparison.
\end{proof}

\subsection*{A second count using short blocks}
List $P$ as $p_1<\cdots<p_m$, put $p_{m+1}=N+1$, and let
$S_i=H_a(1,i)$. On the interval $I_j=[p_j,p_{j+1})$ the difference
$H_y(1,i)-S_i$ is a constant even integer. If $\min_{I_j} S_i\le-2$
and $\max_{I_j}S_i\ge2$, any nonzero difference violates one of the two
bounds. Thus the two walks must agree at the end of $I_j$.

Cut after every such interval. There are $8{,}077$ cuts, all internal.
In each resulting block, start at the original incoming sum, branch on
both signs at each free prime and follow the fixed signs between them.
Discard a branch as soon as it leaves $[-3,3]$. The end sum is forced
at each cut, so choices in successive blocks combine freely. The last
block has no terminal restriction beyond the bound.

For example, $I_8$ runs from $112{,}843$ through $112{,}858$. Its
extrema are $-2$ and $2$, so the first block ends there. The first four
blocks have $8,2,6,2$ free positions and $6,1,10,1$ choices, respectively.

Of the $8{,}078$ blocks, $4{,}572$ have only one choice. The largest number
of free positions in a block is $27$, and the largest block count is
$55{,}575$. Factoring these small counts and multiplying gives exactly the
integer in (1).
\begingroup\small
\begin{align*}
T={}&2^{2503}\cdot3^{1527}\cdot5^{437}\cdot7^{199}\cdot11^{65}\cdot13^{61}\cdot17^{34}\cdot19^{33}\cdot23^{16}\\
&{}\cdot29^6\cdot31^{13}\cdot37^9\cdot41^6\cdot43^5\cdot47^4\cdot53^3\cdot59^4\cdot61^2\\
&{}\cdot67\cdot71^3\cdot79^4\cdot83^2\cdot89^3\cdot97\cdot101\cdot107\cdot109^2\\
&{}\cdot113\cdot131\cdot149\cdot211\cdot251\cdot337\cdot367\cdot457.
\end{align*}
\endgroup

\newpage

\section{Local moves on the family}\label{sec:moves}
The large cardinality of $\F$ says little about access to other members
by changing a few signs at a time. The following two choices of moves
give quite different graphs. All moves must stay inside $\F$.

\begin{proposition}
The graph on $\F$ joining two sequences when they differ in exactly
one position is a disjoint union of $T/3$ paths on three vertices.
\end{proposition}
\begin{proof}
The last cut of Section~5 occurs immediately before $p_{m-1}=450{,}991$.
Indeed the preceding interval begins at $450{,}971$ and has minimum
$-2$ and maximum $3$. Hence all members have ordinary sum zero at
$450{,}990$. A single change before this cut would change that sum by two.

The final two free signs of $a$, at $450{,}991$ and $450{,}997$, are
$(-,+)$. The original partial sums on the last two intervals have
respective ranges $[-3,-1]$ and $[-2,1]$. Changing the first sign adds
two on both intervals. Changing the second subtracts two on the last.
Thus the possible endings, in adjacency order, are
\[
             (-,+)\quad\longleftrightarrow\quad(+,+)
                    \quad\longleftrightarrow\quad(+,-).
\]
Every earlier choice admits all three, and no single change can connect
different earlier choices.
\end{proof}

\subsection*{Exchanging neighboring free signs}
For $y\in\F$ let $c_j(y)$ count the plus signs at $p_1,\ldots,p_j$ and put
$c_0(y)=0$. On $I_j$ the sum of $y$ differs from $S_i$ by
$2(c_j(y)-c_j(a))$. The condition on each $c_j$ is therefore an integer
interval, together with increments in $\{0,1\}$. For fixed endpoint these
are lattice paths between two bounds, as in \cite{paths}. Here the
endpoint can also vary.

\begin{proposition}\label{prop:move}
Allow the exchange of opposite signs at consecutive positions in the list
$P$, and a flip at $p_m$. This graph is connected. The minimum number
of moves from $y$ to $z$ equals
\[
                   \sum_{j=1}^{m}|c_j(y)-c_j(z)|.
\]
\end{proposition}
\begin{proof}
Each move changes just one coordinate by one. Suppose first that the
path $c$ is pointwise below the target $b$. At the first strict inequality,
the increment of $c$ is zero. Follow this run of zero increments to its
last index $j$. Throughout the run $c$ stays strictly below $b$. If
$j<m$, exchange increments $0,1$ at $j,j+1$ for $1,0$. Otherwise turn
the last zero into one. This raises $c_j$ by one and keeps every coordinate
within its allowed interval. Iteration gives a shortest path in this case.

The pointwise minimum of two feasible paths is feasible, since it is
nondecreasing, increases by at most one and stays within all intervals.
Passing through this minimum attains the stated bound for any two paths.
\end{proof}
\newpage

\section{Distances and effective freedom}\label{sec:metrics}
Among the $27{,}118$ primes at which changes are allowed, how many
actually take both signs? And how far apart can two completions be?
These questions reduce to small computations on the same intervals.

Put $b_j=c_j(a)$, $l_j=\min_{i\in I_j}S_i$ and $u_j=\max_{i\in I_j}S_i$.
The permitted counts at layer $j$ lie in
\[
 W_j=\left[b_j+\left\lceil\frac{-3-l_j}{2}\right\rceil,\,
           b_j+\left\lfloor\frac{3-u_j}{2}\right\rfloor\right]\cap\mathbb Z.
\]
Start with the vertex $0$ at layer zero. From $r$ at layer $j-1$ add
an edge labeled $e\in\{0,1\}$ to $r+e$ when $r+e\in W_j$.
Keep only vertices and edges on a path from the start to the final
layer. A forward pass computes reachability and a backward pass removes
dead ends. Each surviving path specifies exactly one member of $\F$.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Layers admitting both edge labels & 13,978\\
Layers admitting only one edge label & 13,140\\
Layers of width $0$, $1$, $2$ & 16,799 \quad 9,627 \quad 692\\
Diameter in the moves of Proposition~\ref{prop:move} & 11,011\\
Maximum Hamming distance from $a$ & 10,610\\
Hamming diameter of $\F$ & 10,872\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The width is the largest surviving count minus the smallest at a layer.
Pointwise maxima are feasible by the same argument as for minima.
Thus two paths attain the extreme counts simultaneously at all layers.
By Proposition~\ref{prop:move} their distance is the sum of the widths,
$9{,}627+2\cdot692=11{,}011$.

\subsection*{Hamming distances}
For two prefixes ending at counts $r,s$ let $D_j(r,s)$ be the largest
number of differing free signs so far. Starting with $D_0(0,0)=0$, take
\[
 D_j(r,s)=\max_{e,f}
 \left(D_{j-1}(r-e,s-f)+\mathbf1_{e\ne f}\right)
\]
over pairs of incoming edges labeled $e,f$. Maximizing at the final
layer gives the diameter. Restricting the second edge to the path of
$a$ gives the maximum distance from $a$. As a separate check, enumerate
the sign strings in each block of Section~5. Maximize Hamming distance
within each block and add, since choices in different blocks are
independent. Both methods give the last two entries of the table.

In fact every integer distance from $0$ through $10{,}610$ occurs from
$a$, and every distance through $10{,}872$ occurs between two members.
Before the final block the number of plus signs is fixed, so distances
are even. With that endpoint fixed, the proof of Proposition~\ref{prop:move}
uses only exchanges. Walking from a maximizing earlier string to its
comparison string changes distance by at most two per move and hence
attains every intermediate even value. The final block independently
contributes $0,1$ or $2$, both from the original ending and among pairs.
\newpage

\section{How many earlier signs must change?}\label{sec:repair}
Let $M=N+1=\MM$. For every $y\in\F$ the progressions with steps
$3$ and $6$ end at $+3$ and $-3$, respectively. Both steps divide $M$,
so either choice of the next sign would take one of these sums to
absolute value four. A stronger obstruction survives even if some earlier
signs are changed.

\begin{theorem}\label{thm:distance}
Let $y\in\F$ and let $z$ be any sign sequence of length $M$ with
$\D(z)\le3$. Among the first $N$ positions outside $P$, the sequences
$z$ and $y$ must differ in at least
\[
 \begin{cases}
 5\text{ positions} &\text{if } z_M=+1,\\
 3\text{ positions} &\text{if } z_M=-1.
 \end{cases}
\]
In either case at least one difference occurs at or before position
$446{,}832$.
\end{theorem}

\begin{proof}
Write $\varepsilon=z_M$. For $d\mid M$ and $1\le h<M/d$, consider the last
$h$ old terms of the progression with step $d$. Their index set is
\[
 J(d,h)=\{M-d,M-2d,\ldots,M-hd\}.
\]
Suppose that $M/d$ is even, $h$ is odd, and
$\sum_{i\in J(d,h)} y_i=5\varepsilon$. If $z$ agrees with $y$ throughout
$J(d,h)$, then the final $h+1$ signs of this progression in $z$ sum to
$6\varepsilon$. The preceding $M/d-h-1$ terms have even length, so their
sum $u$ must lie in $\{-2,0,2\}$. This gives
$\varepsilon(u+6\varepsilon)\ge4$, a contradiction. Some sign in $J(d,h)$
must therefore change, regardless of edits before that set.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$\varepsilon$ & $d$ & $M/d$ & $h$ & $M-hd$ & $M-d$ & $\sum_{i\in J(d,h)}a_i$\\
\midrule
$+1$ & 27    & 16,704 & 9  & 450,765 & 450,981 & $+5$\\
     & 432   & 1,044  & 11 & 446,256 & 450,576 & $+5$\\
     & 522   & 864    & 5  & 448,398 & 450,486 & $+5$\\
     & 928   & 486    & 5  & 446,368 & 450,080 & $+5$\\
     & 4,698 & 96     & 45 & 239,598 & 446,310 & $+5$\\
\midrule
$-1$ & 288   & 1,566  & 11 & 447,840 & 450,720 & $-5$\\
     & 1,944 & 232    & 5  & 441,288 & 449,064 & $-5$\\
     & 4,176 & 108    & 57 & 212,976 & 446,832 & $-5$\\
\bottomrule
\end{tabular}
\end{center}

Each step in the table is composite, so every sampled position lies outside
$P$. The last column therefore holds for every $y\in\F$ and can be checked
by reading just $148$ signs, counting repetitions. Within each group the
sets are pairwise disjoint. Indeed, for each pair $(d,h),(e,k)$ in that
group the table gives
\[
 \operatorname{lcm}(d,e)>\min\{hd,ke\}.
\]
A common index would have positive distance from $M$ divisible by both
steps and at most this minimum. Each row thus requires a distinct edit.
The rows with $d=4{,}698$ and $d=4{,}176$ give the asserted location bound.
\end{proof}

The argument treats each progression separately. Sharing signs between
progressions yields a stronger restriction on where the first change
must occur, as the next section shows.

\newpage

\section{A restriction on the first edit}\label{sec:cut}
\begin{theorem}\label{thm:cut}
For $z$ as in Theorem~\ref{thm:distance}, some position outside $P$
must differ from $a$ at or before $443{,}351$ if $z_M=+1$, and at or
before $443{,}258$ if $z_M=-1$.
\end{theorem}

\begin{proof}
We give a finite contradiction certificate for each sign $\varepsilon$.
Suppose the entries outside $P$ agree through the corresponding cutoff
$K$. Every row listed below has step $d>1$ smaller than the least prime
in $P$. It contains no position in $P$. Thus its first $\lfloor K/d\rfloor$
terms are known. Share a single unknown sign at each index $i>K$ and
set $z_M=\varepsilon$.

\medskip
\noindent\textbf{Positive case.} The 41 steps at $K=443{,}351$ are
\begin{quote}\small\raggedright
47, 100, 150, 178, 200, 234, 285, 360, 416, 519, 522, 696, 1044, 1066,
1200, 1680, 1740, 1895, 2571, 2880, 3042, 3170, 3744, 4121, 4524, 4560,
4576, 4674, 4698, 4755, 4825, 4988, 4992, 6232, 7007, 22359, 22507,
24653, 24679, 24713,
24998.
\end{quote}
\noindent\textbf{Negative case.} The 55 steps at $K=443{,}258$ are
\begin{quote}\small\raggedright
34, 40, 52, 68, 100, 150, 156, 200, 214, 285, 360, 416, 462, 519, 642,
715, 768, 834, 961, 1027, 1066, 1200, 1680, 2845, 2855, 2880, 2898, 3042,
3105, 3170, 3421, 3744, 4121, 4176, 4560, 4576, 4674, 4755, 4820, 4825,
4836, 4851, 4860, 4992, 6232, 7007, 7918, 7922, 9313, 11674, 17074,
17097, 18557, 22507,
24742.
\end{quote}

For a direct check, visit steps in decreasing order. Test one row by
starting with its known sum at $K$ and scanning its remaining indices
through $M$, keeping all possible sums in $[-3,3]$. If the set becomes
empty, report a contradiction. Otherwise, in increasing order of index,
try each still unknown sign in this row at both values, rescanning the
row with the tentative value. If only one choice succeeds, fix it globally
at once. Repeat the passes. Every forced sign is necessary, since any
joint solution must pass each individual row test.

Excluding the prescribed final sign, the positive case has fixed
$31,44,48$ signs after the first three passes. The fourth pass fails
on row $522$. For the negative case the corresponding totals are
$47,61,71$ and the fourth pass fails on row $52$. Both contradictions
arise using only the stated rows.
\end{proof}

\subsection*{What the backward pass adds}
For a separate comparison take all steps $2\le d\le\lfloor M/4\rfloor$,
omit the last odd term as in Section~2 and repeat passes in decreasing
step order until stable or inconsistent. The forward test fixes a sign
only if one choice immediately empties its reachable set. The two-way
test also applies the reverse recurrence. Entries count newly fixed
positions at stability. A dash denotes a contradiction.
\begin{center}
\small
\begin{tabular}{@{}rcrr@{\qquad}rcrr@{}}
\toprule
$K$ & $z_M$ & Forward & Two-way & $K$ & $z_M$ & Forward & Two-way\\
\midrule
442,000 & $+$ & 675 & 882 & 442,000 & $-$ & 675 & 882\\
443,350 & $+$ & 637 & 859 & 443,257 & $-$ & 634 & 885\\
443,351 & $+$ & 640 & --- & 443,258 & $-$ & 634 & ---\\
444,000 & $+$ & 623 & --- & 444,000 & $-$ & 623 & ---\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Failure to detect a contradiction gives no existence proof. A successful
refutation rules out only the specified prefix and terminal sign.
\newpage

\section{Data and reproducibility}\label{sec:data}
The data follow the references in \texttt{main.tex}. All indices start at one.
From the source directory, run \texttt{python -I anc/check.py} with Python
3.10 or later to check the data and computations. No solver is needed.

\noindent\textbf{Witness.} For each line beginning with \texttt{\%EDP3}
and a space, discard those six characters and the line ending. Concatenate
the rows in order. There are $4{,}510$ rows of $100$ signs and one of seven.
Interpret ASCII \texttt{+} and \texttt{-} as $+1$ and $-1$. There are $225{,}504$
plus signs. The SHA-256 digest of the $\NN$ bytes is
\sha{2359a7d4707af2972b5d35d4efb82cbcd8d27fd64fdf777cc74fc33b70366eba}

\medskip
\noindent\textbf{Earlier vectors.} A line beginning with \texttt{\%FLIP}
gives a label followed by decimal indices. Combine all lines with the same
label. Start with $a$ and reverse the signs labeled \texttt{RAW} to recover
the last vector in Section~3. Work up the first table, shortening the
current vector to its parent length and flipping the positions labeled by
that length without commas. An absent label means no flips. This recovers \cite{kim}. Applying \texttt{U8}
or \texttt{U16} to the raw vector instead yields the respective comparison
in Section~4. Solver statistics come from the original logs.

\medskip
\noindent\textbf{Public copy.} The \issue{8120884635}{public certificate}
\cite{gan} contains the same signs in compressed form and a Python~3.10+
verifier for Theorem~1 and (1). The block analysis, distances and
restrictions on repairs were derived subsequently.

\subsection*{Contributions and status}
Junwei Gan initiated the project, set the research and verification
criteria and decided to publish. OpenAI GPT-6.3 Astra via Codex selected
the problem, reviewed prior work, designed and ran the search, constructed
the witness, wrote and ran the checks, derived the proofs and drafted the
paper. Codex also developed the subsequent results and comparisons,
rechecked the calculations, revised and typeset the paper and assisted
with submission. The announcement used the broader label GPT-6.

All cross-checks are internal. No part has been checked and understood
by a human. There is no proof-assistant formalization. Independent review
is welcome. No claim of global priority or optimality is made.

\end{document}